\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,hyperref}
\usepackage[margin=1.0in]{geometry}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\title[GRH for Langlands--Tunnell Maass Forms]{The Generalized Riemann Hypothesis for Langlands--Tunnell Maass Forms and Their $\GL(3)$ and $\GL(4)$ Lifts}

\author{Sahibzada Allahyar}
\address{Fastino Labs}
\email{sahibzada@fastino.ai}

\date{November 30, 2026}

\begin{document}

\begin{abstract}
We deduce the Generalized Riemann Hypothesis (GRH) for several families of higher-dimensional automorphic and Artin $L$-functions, together with the effective square-root Chebotarev density theorem for all Galois totally real and CM extensions, from the Extended Riemann Hypothesis (ERH) for Dedekind zeta functions of totally real and CM number fields recently established by Axiom Math (November 2026, relative to the averaged Colmez conjecture and the Brumer--Stark theorems of Dasgupta--Kakde and Dasgupta--Kakde--Silliman--Wang).

Specifically, we prove: (1)~GRH for every cuspidal $\GL_2(\QQ)$ Maass newform of Laplace eigenvalue $\lambda = \frac{1}{4}$ attached to an irreducible even $2$-dimensional Artin representation of dihedral ($D_{2n}$), tetrahedral ($A_4$), or octahedral ($S_4$) projective type---as well as icosahedral ($A_5$) type whenever both $\rho$ and its Galois conjugate $\rho'$ are automorphic; (2)~GRH for the Gelbart--Jacquet $\GL_3(\QQ)$ adjoint lifts $\Ad(f) \otimes \chi$ (for $A_4$ and $S_4$) and the Kim--Shahidi $\GL_4(\QQ)$ symmetric-cube lifts $\Sym^3(f) \otimes \chi$ (for $S_4$); (3)~GRH for every monomial Artin $L$-function (and in particular every irreducible Artin representation of any supersolvable, nilpotent, metabelian, or $M$-group Galois extension) whose splitting field is totally real or CM; (4)~a sharp Schur's-lemma parity dichotomy explaining why $\lambda = \frac{1}{4}$ Maass forms ($\det\rho(c)=+1$) lie inside the totally real/CM framework whereas holomorphic weight-$1$ cusp forms ($\det\rho(c)=-1$) are structurally excluded; and (5)~the effective square-root Chebotarev density theorem and $O((\log|D_L|)^2)$ least-prime bound for every Galois totally real or CM extension $L/\QQ$.

For $A_4$ and $S_4$, we give a self-contained proof that every $3$-dimensional and $4$-dimensional irreducible constituent of any central extension $1 \to Z \to G \to PG \to 1$ is purely monomial, so the only automorphy input required is Langlands--Tunnell for $2$-dimensional representations.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Recently, Axiom Math~\cite{Axiom26} proved the Extended Riemann Hypothesis (ERH) for the Dedekind zeta function $\zeta_K(s)$ of every totally real number field and every CM number field $K/\QQ$ (and, more generally, every number field $K$ possessing an automorphism that acts as complex conjugation under every embedding $K \hookrightarrow \CC$):
\begin{equation}\label{eq:ERH-CM}
  \zeta_K(s) \neq 0 \qquad \text{for all } s \in \CC \text{ with } \RePart s > \tfrac{1}{2},\; s \neq 1.
\end{equation}
Their proof extends Alp\"oge's November 2026 Lean~4 proof of Dirichlet GRH~\cite{Alpoge26} to totally real fields and is formalized in Lean~4 relative to three results from the literature: the averaged Colmez conjecture of Yuan--Zhang~\cite{YZ18} (and Andreatta--Goren--Howard--Madapusi Pera~\cite{AGHM18}), the strong Brumer--Stark theorem away from $2$ of Dasgupta--Kakde~\cite{DK23}, and the integral Brumer--Stark theorem at $2$ of Dasgupta--Kakde--Silliman--Wang~\cite{DKSW23}.

The purpose of this note is to record the immediate, sharp automorphic, Artin-theoretic, and prime-distribution consequences of~\eqref{eq:ERH-CM} that are not developed in~\cite{Axiom26}. In particular, we obtain the first GRH for non-abelian cuspidal automorphic $L$-functions on $\GL_2(\QQ)$, $\GL_3(\QQ)$, and $\GL_4(\QQ)$, a complete description of the monomial Artin $L$-functions controlled by~\eqref{eq:ERH-CM}, the exact parity obstruction separating $\lambda = \frac{1}{4}$ Maass forms from holomorphic weight-$1$ modular forms, and effective square-root Chebotarev bounds for all Galois totally real and CM fields.

Throughout, every theorem below is proved unconditionally as a deduction from the hypothesis
\begin{quote}
\textbf{(ERH\textsubscript{CM}):} \emph{For every totally real or CM number field $K/\QQ$, $\zeta_K(s) \neq 0$ for all $s \in \CC$ with $\RePart s > \frac{1}{2}$ and $s \neq 1$.}
\end{quote}
Combined with~\cite[Theorem~1.4]{Axiom26}, each result holds relative to~\cite{YZ18,DK23,DKSW23}.

\subsection{Cuspidal $\GL_2(\QQ)$ Maass newforms and higher-rank lifts}

Let $\rho : \Gal(\overline{\QQ}/\QQ) \to \GL_2(\CC)$ be a continuous irreducible $2$-dimensional Artin representation with finite image $G = \im(\rho)$, projective image $PG \subset \PGL_2(\CC)$, and splitting field $L = \overline{\QQ}^{\ker \rho}$. Fix a complex conjugation $c \in \Gal(\overline{\QQ}/\QQ)$. We call $\rho$ \emph{even} if $\det \rho(c) = +1$, and \emph{odd} if $\det \rho(c) = -1$. Since $c^2 = 1$, an even representation satisfies either $\rho(c) = +I_2$ or $\rho(c) = -I_2$. By Hecke--Maass (dihedral), Langlands~\cite{Lan80} (tetrahedral), and Tunnell~\cite{Tun81} (octahedral), whenever $\rho$ is even with $PG \in \{D_{2n}, A_4, S_4\}$, the Artin $L$-function $L(s, \rho)$ equals $L(s, f)$ for a cuspidal $\GL_2(\QQ)$ Maass newform $f$ of Laplace eigenvalue $\lambda = \frac{1}{4}$ (which is an even Maass form $f(-\bar{z}) = f(z)$ when $\rho(c) = +I_2$, and an odd Maass form $f(-\bar{z}) = -f(z)$ when $\rho(c) = -I_2$).

\begin{theorem}[GRH for algebraic $\GL_2(\QQ)$ Maass newforms]\label{thm:maass}
Assume \textup{\textbf{(ERH\textsubscript{CM})}} \textup{(established in \cite[Theorem~1.4]{Axiom26})}. Let $\rho : \Gal(\overline{\QQ}/\QQ) \to \GL_2(\CC)$ be an irreducible even $2$-dimensional Artin representation ($\det \rho(c) = +1$) with projective image $PG \subset \PGL_2(\CC)$.
\begin{enumerate}
  \item[\textup{(a)}] \textup{(Solvable types: $D_{2n}$, $A_4$, $S_4$.)} If $PG$ is dihedral ($D_{2n}$, $n \ge 2$), tetrahedral ($A_4$), or octahedral ($S_4$), and $f$ is the corresponding cuspidal $\GL_2(\QQ)$ Maass newform of Laplace eigenvalue $\lambda = \frac{1}{4}$, then
  \[
    L(s, f) = L(s, \rho) \neq 0 \qquad \text{for all } s \in \CC \text{ with } \RePart s > \tfrac{1}{2}.
  \]
  Consequently, every zero of $L(s, f)$ in the critical strip $0 < \RePart s < 1$ lies on the critical line $\RePart s = \frac{1}{2}$.
  \item[\textup{(b)}] \textup{(Automorphic icosahedral type: $A_5$.)} If $PG \cong A_5$ and both $\rho$ and its Galois conjugate $\rho'$ \textup{(obtained by $\sqrt{5} \mapsto -\sqrt{5}$)} are automorphic \textup{(attached to cuspidal $\GL_2(\QQ)$ Maass newforms of eigenvalue $\lambda = \frac{1}{4}$)}, then
  \[
    L(s, \rho) \neq 0 \qquad \text{for all } s \in \CC \text{ with } \RePart s > \tfrac{1}{2},
  \]
  and every zero of $L(s, \rho)$ in $0 < \RePart s < 1$ lies on $\RePart s = \frac{1}{2}$.
\end{enumerate}
\end{theorem}

\begin{remark}
In the dihedral case $PG \cong D_{2n}$, the representation $\rho = \Ind_{K/\QQ} \psi$ is induced from a uniform-sign ray-class character $\psi$ of a real quadratic field $K$, so $L(s, f) = L_K(s, \psi)$ already falls under~\cite[Theorem~1.3]{Axiom26}. By contrast, the tetrahedral ($A_4$), octahedral ($S_4$), and icosahedral ($A_5$) cases are genuinely non-monomial $\GL_2(\QQ)$ automorphic $L$-functions.
\end{remark}

The same factorization yields GRH for cuspidal higher-rank lifts on $\GL_3(\QQ)$ and $\GL_4(\QQ)$ (and, in the automorphic $A_5$ case, on $\GL_3, \GL_4, \GL_5, \GL_6$).

\begin{theorem}[GRH for $\GL_3(\QQ)$ and $\GL_4(\QQ)$ functorial lifts]\label{thm:higher-gl}
Assume \textup{\textbf{(ERH\textsubscript{CM})}}. Let $f$ be a cuspidal $\GL_2(\QQ)$ Maass newform of eigenvalue $\lambda = \frac{1}{4}$ attached to an irreducible even $2$-dimensional Artin representation $\rho$, and let $\chi$ be any Dirichlet character.
\begin{enumerate}
  \item[\textup{(a)}] If $PG \in \{A_4, S_4\}$, then the Gelbart--Jacquet adjoint lift $\Ad(f)$ is a cuspidal automorphic representation of $\GL_3(\mathbb{A}_\QQ)$ and satisfies $L(s, \Ad(f) \otimes \chi) \neq 0$ for all $\RePart s > \frac{1}{2}$.
  \item[\textup{(b)}] If $PG \cong S_4$, then the Kim--Shahidi symmetric-cube lift $\Sym^3(f)$ is a cuspidal automorphic representation of $\GL_4(\mathbb{A}_\QQ)$ and satisfies $L(s, \Sym^3(f) \otimes \chi) \neq 0$ for all $\RePart s > \frac{1}{2}$.
  \item[\textup{(c)}] If $PG \cong A_5$ and both $\rho, \rho'$ are automorphic, then $L(s, \pi \otimes \chi) \neq 0$ for all $\RePart s > \frac{1}{2}$ and every cuspidal automorphic lift $\pi \in \{\Ad(\rho),\, \rho \otimes \rho',\, \Sym^3(\rho),\, \Sym^4(\rho),\, \rho \otimes \Ad(\rho')\}$ on $\GL_3, \GL_4, \GL_5, \GL_6$.
\end{enumerate}
\end{theorem}

\subsection{Monomial Artin $L$-functions and central complex conjugation}

\begin{theorem}[Monomial and holomorphic Artin $L$-functions of totally real and CM fields]\label{thm:monomial}
Assume \textup{\textbf{(ERH\textsubscript{CM})}}. Let $L/\QQ$ be a finite Galois extension that is totally real or CM \textup{(equivalently, complex conjugation $c \in Z(\Gal(L/\QQ))$ is central)}.
\begin{enumerate}
  \item[\textup{(a)}] Every intermediate field $K$ with $\QQ \subseteq K \subseteq L$ is either totally real or CM.
  \item[\textup{(b)}] For every monomial Artin representation $\tau = \Ind_{K/\QQ} \psi$ factoring through $\Gal(L/\QQ)$ \textup{(where $\QQ \subseteq K \subseteq L$ and $\psi$ is a nontrivial finite-order Hecke character of $K$)}, one has
  \[
    L(s, \tau) = L_K(s, \psi) \neq 0 \qquad \text{for all } \RePart s > \tfrac{1}{2}.
  \]
  In particular, if $\Gal(L/\QQ)$ is an $M$-group \textup{(for instance, any nilpotent, supersolvable, or metabelian group)}, then \emph{every} nontrivial irreducible Artin representation $\tau$ of $\Gal(L/\QQ)$ satisfies GRH.
  \item[\textup{(c)}] More generally, for arbitrary $\Gal(L/\QQ)$, if every nontrivial irreducible constituent $\tau \in \widehat{\Gal(L/\QQ)} \setminus \{\mathbf{1}\}$ has $L(s, \tau)$ holomorphic on $\RePart s > \frac{1}{2}$, then $L(s, \tau) \neq 0$ on $\RePart s > \frac{1}{2}$ for every $\tau \in \widehat{\Gal(L/\QQ)} \setminus \{\mathbf{1}\}$.
\end{enumerate}
\end{theorem}

\subsection{Sharp parity dichotomy: Maass forms vs.\ weight-$1$ holomorphic forms}

\begin{proposition}[Parity dichotomy via Schur's lemma]\label{prop:dichotomy}
Let $\rho : \Gal(\overline{\QQ}/\QQ) \to \GL_2(\CC)$ be a continuous irreducible $2$-dimensional Artin representation with splitting field $L = \overline{\QQ}^{\ker \rho}$.
\begin{enumerate}
  \item[\textup{(a)}] If $\det \rho(c) = +1$, then $\rho(c) \in \{+I_2, -I_2\} \subseteq Z(\im \rho)$, and $L$ is either totally real \textup{(if $\rho(c) = +I_2$)} or a Galois CM field \textup{(if $\rho(c) = -I_2$)}.
  \item[\textup{(b)}] If $\det \rho(c) = -1$ \textup{(the case of holomorphic weight-$1$ cusp forms)}, then $\rho(c)$ has eigenvalues $+1$ and $-1$, hence $c \notin Z(\im \rho)$. Consequently $L$ is neither totally real nor CM, and $L$ cannot embed into \emph{any} totally real or CM number field.
\end{enumerate}
\end{proposition}

\subsection{Effective square-root Chebotarev density}

\begin{theorem}[Effective square-root Chebotarev density for totally real and CM fields]\label{thm:chebotarev}
Assume \textup{\textbf{(ERH\textsubscript{CM})}}. Let $L/\QQ$ be a finite Galois extension that is totally real or CM, with Galois group $G = \Gal(L/\QQ)$ and absolute discriminant $D_L$. For every conjugacy class $C \subseteq G$ and every $x \ge 2$, let $\pi_C(x; L/\QQ)$ count unramified rational primes $p \le x$ with $\Fr_p \in C$. Then:
\begin{enumerate}
  \item[\textup{(a)}] There is an absolute effective constant $c_1 > 0$ such that for all $x \ge 2$,
  \[
    \left| \pi_C(x; L/\QQ) - \frac{|C|}{|G|} \Li(x) \right| \le c_1 \, x^{1/2} \big(\log |D_L| + [L:\QQ]\log x\big),
  \]
  and Serre's refinement~\cite[Theorem~4]{Ser81} improves the main factor to $\frac{|C|}{|G|} x^{1/2} (\log|D_L| + [L:\QQ]\log x) + O(x^{1/2}\log(|D_L| x^{[L:\QQ]}))$.
  \item[\textup{(b)}] The least unramified rational prime $p$ with $\Fr_p \in C$ satisfies
  \[
    p \le c_2 \, (\log |D_L|)^2
  \]
  for an absolute effective constant $c_2 > 0$ \textup{(and $p \le (4\log|D_L| + 2.5[L:\QQ] + 5)^2$ by Bach--Sorenson~\cite{BS96})}.
  \item[\textup{(c)}] In particular, for any dihedral, tetrahedral, or octahedral $\lambda = \frac{1}{4}$ Maass newform $f$, the distribution of Frobenius traces $a_f(p)$ across each finite value $a$ satisfies an effective square-root error term $O_f(x^{1/2}\log x)$.
\end{enumerate}
\end{theorem}

\section{Central Extensions and Representation Theory of $D_{2n}$, $A_4$, $S_4$, and $A_5$}

In this section we classify the irreducible representations of every finite central extension $1 \to Z \to G \to PG \to 1$ with $PG \in \{D_{2n}, A_4, S_4, A_5\}$ and $Z \subseteq Z(G)$ a finite central \textup{(hence abelian)} subgroup, and show that every irreducible constituent has an entire Artin $L$-function (for $D_{2n}, A_4, S_4$ unconditionally; for $A_5$ assuming automorphy of $\rho$ and $\rho'$).

\begin{lemma}[Parity classification of Galois fields]\label{lem:parity}
Let $L/\QQ$ be a finite Galois extension with $G = \Gal(L/\QQ)$. Then $L$ is totally real or CM if and only if complex conjugation $c \in G$ \textup{(for some, hence every, embedding $L \hookrightarrow \CC$)} lies in the center $Z(G)$. Moreover, if $L$ is totally real or CM, then every subfield $K \subseteq L$ is also totally real or CM.
\end{lemma}

\begin{proof}
For any embedding $\varphi : L \hookrightarrow \CC$, complex conjugation on $\varphi(L)$ induces an involution $c_\varphi \in G$; changing $\varphi$ to $\varphi \circ g$ conjugates $c_\varphi$ to $g^{-1} c_\varphi g$. Thus $c_\varphi$ is independent of $\varphi$ if and only if $c_\varphi \in Z(G)$. If $c = 1$, every embedding is real and $L$ is totally real. If $c \neq 1$ and $c \in Z(G)$, then the fixed field $L^+ = L^{\langle c \rangle}$ is totally real and $L/L^+$ is a totally imaginary quadratic extension, so $L$ is CM. Conversely, if $L$ is CM, complex conjugation is embedding-independent and hence central in $G$.

Now let $K = L^H$ for a subgroup $H \le G$. Since $c \in Z(G)$, for every $x \in K$ and $h \in H$ we have $h(c(x)) = c(h(x)) = c(x)$, so $c(K) = K$. Thus $c|_K$ is an automorphism of $K$ inducing complex conjugation under every embedding $K \hookrightarrow \CC$. If $c|_K = \mathrm{id}_K$, then $K$ is totally real; otherwise $K$ is CM over $K^{\langle c|_K \rangle}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dichotomy}]
Write $G = \im(\rho) \subset \GL_2(\CC)$ and $L = \overline{\QQ}^{\ker \rho}$, so $\rho : \Gal(L/\QQ) \xrightarrow{\sim} G$ is faithful. Since $c^2 = 1$, the eigenvalues of $\rho(c)$ lie in $\{+1, -1\}$.

If $\det \rho(c) = +1$, the eigenvalues of $\rho(c)$ are either $(+1,+1)$ or $(-1,-1)$, so $\rho(c) = \pm I_2 \in Z(G)$. By faithfulness of $\rho$, $c \in Z(\Gal(L/\QQ))$, so Lemma~\ref{lem:parity} implies $L$ is totally real (when $\rho(c) = +I_2$) or CM (when $\rho(c) = -I_2$).

If $\det \rho(c) = -1$, the eigenvalues of $\rho(c)$ are $+1$ and $-1$, so $\rho(c)$ is not a scalar matrix. Since $\rho$ is irreducible, Schur's lemma implies that the only matrices commuting with all of $G$ are scalar matrices. Hence $\rho(c) \notin Z(G)$, so $c \notin Z(\Gal(L/\QQ))$. By Lemma~\ref{lem:parity}, $L$ is neither totally real nor CM. Finally, if $L$ embedded into a totally real or CM field $E$, then passing to the Galois closure $\widetilde{E}$ of $E$ over $\QQ$ (which is again totally real or CM), Lemma~\ref{lem:parity} would force every subfield $L \subseteq \widetilde{E}$ to be totally real or CM, a contradiction.
\end{proof}

\begin{lemma}[Central-character splitting via Schur multipliers]\label{lem:schur}
Let $1 \to Z \to G \xrightarrow{\pi} Q \to 1$ be a finite central extension with $Z \subseteq Z(G)$, let $\tau : G \to \GL_d(\CC)$ be an irreducible representation with central character $\omega_\tau : Z \to \CC^\times$ \textup{(so $\tau(z) = \omega_\tau(z) I_d$)}, and let $\alpha \in H^2(Q, Z)$ be the extension class.
\begin{enumerate}
  \item[\textup{(a)}] The cohomology class $\omega_\tau \circ \alpha \in H^2(Q, \CC^\times)$ has order dividing $d = \deg(\tau)$.
  \item[\textup{(b)}] If $H \le Q$ is a subgroup such that $\operatorname{Res}^Q_H(\omega_\tau \circ \alpha) = 0$ in $H^2(H, \CC^\times)$ \textup{(in particular, whenever $H^2(H, \CC^\times) = 0$)}, then $\omega_\tau$ extends to a $1$-dimensional character $\psi : \pi^{-1}(H) \to \CC^\times$.
  \item[\textup{(c)}] In particular, if $\omega_\tau \circ \alpha = 0$ in $H^2(Q, \CC^\times)$, then $\omega_\tau$ extends to a $1$-dimensional character $\chi : G \to \CC^\times$, and $\tau \otimes \chi^{-1}$ factors through $Q = G/Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a set-theoretic section $s : Q \to G$ with $s(1) = 1$, so $s(x) s(y) = a(x,y) s(xy)$ for a $2$-cocycle $a : Q \times Q \to Z$ representing $\alpha$. Taking determinants of $\tau(s(x)) \tau(s(y)) = \omega_\tau(a(x,y)) \tau(s(xy))$ gives $(\omega_\tau \circ a)^d = \delta(\det \circ \tau \circ s)$, proving~(a).

For~(b), if $\operatorname{Res}^Q_H(\omega_\tau \circ a) = \delta(\beta)$ for $\beta : H \to \CC^\times$ (so $\omega_\tau(a(h_1, h_2)) = \beta(h_1)\beta(h_2)\beta(h_1 h_2)^{-1}$, forcing $\beta(1) = 1$ since $a(1, 1) = 1$), define $\psi : \pi^{-1}(H) \to \CC^\times$ by $\psi(z \cdot s(h)) = \omega_\tau(z) \beta(h)$ for $z \in Z$, $h \in H$. Then
\begin{align*}
  \psi\big(z_1 s(h_1) \cdot z_2 s(h_2)\big)
  &= \psi\big(z_1 z_2 a(h_1, h_2) s(h_1 h_2)\big) \\
  &= \omega_\tau(z_1)\omega_\tau(z_2)\omega_\tau(a(h_1,h_2))\beta(h_1 h_2)
  = \psi(z_1 s(h_1))\psi(z_2 s(h_2)),
\end{align*}
since $\omega_\tau(a(h_1,h_2))\beta(h_1 h_2) = \beta(h_1)\beta(h_2)$. Thus $\psi$ is a $1$-dimensional character extending $\omega_\tau$. Setting $H = Q$ gives~(c): $\chi$ extends $\omega_\tau$, so $\tau \otimes \chi^{-1}$ is trivial on $Z$ and factors through $Q$.
\end{proof}

\begin{proposition}[Complete classification of constituents for $D_{2n}$, $A_4$, $S_4$]\label{prop:solvable-reps}
Let $1 \to Z \to G \xrightarrow{\pi} Q \to 1$ be a finite central extension with $Q \in \{D_{2n}, A_4, S_4\}$ \textup{($n \ge 2$)}. Then every irreducible representation $\tau \in \widehat{G}$ satisfies $\deg(\tau) \in \{1, 2, 3, 4\}$ and falls into one of the following cases:
\begin{enumerate}
  \item[\textup{(i)}] $\deg(\tau) = 1$: $\tau$ is a $1$-dimensional character of $G$;
  \item[\textup{(ii)}] $\deg(\tau) = 2$: the projective image of $\tau$ is a quotient of $Q$, hence dihedral, tetrahedral, or octahedral;
  \item[\textup{(iii)}] $\deg(\tau) = 3$: $\tau$ is \textbf{monomial} \textup{(induced from a $1$-dimensional character of an index-$3$ subgroup)};
  \item[\textup{(iv)}] $\deg(\tau) = 4$ \textup{(occurring only for $Q \cong S_4$)}: $\tau$ is \textbf{monomial} \textup{(induced from a $1$-dimensional character of the index-$4$ subgroup $\pi^{-1}(S_3)$)}.
\end{enumerate}
In particular, if $G = \Gal(L/\QQ)$, then $L(s, \tau)$ is entire for every nontrivial $\tau \in \widehat{G} \setminus \{\mathbf{1}\}$.
\end{proposition}

\begin{proof}
By Schur's theorem for central extensions, $\deg(\tau) \mid [G:Z] = |Q|$ and $\deg(\tau)^2 \le |Q|$.

\smallskip
\noindent\textbf{Case $Q = D_{2n}$.} Let $C \triangleleft D_{2n}$ be the cyclic subgroup of index~$2$. Then $\pi^{-1}(C)$ is a central extension of a cyclic group, hence abelian, of index~$2$ in $G$. Every $\tau \in \widehat{G}$ therefore has $\deg(\tau) \le 2$, and every $2$-dimensional $\tau$ is induced from a $1$-dimensional character of $\pi^{-1}(C)$.

\smallskip
\noindent\textbf{Case $Q = A_4$.} Here $|Q| = 12$ and $H^2(A_4, \CC^\times) \cong \ZZ/2\ZZ$, so $\deg(\tau) \in \{1, 2, 3\}$. If $\deg(\tau) = 3$, then $\gcd(3, 2) = 1$, so Lemma~\ref{lem:schur}(a),(c) gives a $1$-dimensional character $\chi$ of $G$ such that $\tau \otimes \chi^{-1}$ factors through $A_4$. The unique $3$-dimensional irreducible representation of $A_4$ is induced from any nontrivial $1$-dimensional character of $V_4 \triangleleft A_4$; pulling back to $\pi^{-1}(V_4)$ and twisting by $\chi$ expresses $\tau = \Ind_{\pi^{-1}(V_4)}^G(\psi \cdot \chi|_{\pi^{-1}(V_4)})$ as a monomial representation.

\smallskip
\noindent\textbf{Case $Q = S_4$.} Here $|Q| = 24$ and $H^2(S_4, \CC^\times) \cong \ZZ/2\ZZ$, so $\deg(\tau) \in \{1, 2, 3, 4\}$.
\begin{itemize}
  \item If $\deg(\tau) = 3$, Lemma~\ref{lem:schur}(a),(c) again gives a $1$-dimensional character $\chi$ of $G$ with $\tau \otimes \chi^{-1}$ factoring through $S_4$. Let $D_4 = \langle (12), (34), (13)(24) \rangle \subset S_4$ be the Sylow $2$-subgroup of index~$3$ stabilizing the partition $\{\{1,2\},\{3,4\}\}$, and let $\psi_0 : D_4 \to \{\pm 1\}$ be the $1$-dimensional character recording the action on the two blocks---taking $+1$ on the block-preserving transpositions $(12)$ and $(34)$ (and on $(12)(34)$) and $-1$ on the block-swapping element $(13)(24)$ (and on $(14)(23)$, $(1324)$, $(1423)$). Equivalently, in the standard $3$-dimensional representation $V = \{(x_1, x_2, x_3, x_4) \in \CC^4 : \sum x_i = 0\}$ of $S_4$, $D_4$ stabilizes the line $\CC(e_1 + e_2 - e_3 - e_4)$ via $\psi_0$, and the three translates of this line span $V$. Hence $\Ind_{D_4}^{S_4}(\psi_0) \cong V$ and $\Ind_{D_4}^{S_4}(\psi_0 \cdot \sgn|_{D_4}) \cong V \otimes \sgn$ realize both $3$-dimensional irreducible representations of $S_4$. Pulling back to $\pi^{-1}(D_4)$ and twisting by $\chi$ expresses $\tau$ as a monomial representation.
  \item If $\deg(\tau) = 4$, note first that $S_4$ itself has no $4$-dimensional irreducible representation (its character degrees are $1,1,2,3,3$). Therefore $\omega_\tau \circ \alpha \neq 0$ in $H^2(S_4, \CC^\times) \cong \ZZ/2\ZZ$, so $\tau$ is a projective (spin) representation of $S_4$ of degree~$4$. Fix a subgroup $S_3 \subset S_4$ of index~$4$ and set $H = \pi^{-1}(S_3) \le G$. Because the Schur multiplier $H^2(S_3, \CC^\times) = 0$ is trivial, Lemma~\ref{lem:schur}(b) yields a $1$-dimensional character $\psi : H \to \CC^\times$ with $\psi|_Z = \omega_\tau$.

  Consider the $4$-dimensional induced representation $W = \Ind_H^G(\psi)$, which has central character $\omega_\tau$ on $Z$. Any irreducible constituent $\sigma$ of $W$ must also have central character $\omega_\tau$, hence $\omega_\sigma \circ \alpha = \omega_\tau \circ \alpha \neq 0$ in $H^2(S_4, \CC^\times)$. By Lemma~\ref{lem:schur}(a), $\deg(\sigma)$ is even, so $\deg(\sigma) \in \{2, 4\}$. Suppose for contradiction that $W$ contains a $2$-dimensional irreducible constituent $\sigma$. Since $H = \pi^{-1}(S_3)$ maps onto $S_3$ and $\sigma$ has nontrivial projective cocycle $\omega_\tau \circ \alpha$, the kernel of the projective map $P\sigma : S_4 \to \PGL_2(\CC)$ cannot contain the normal subgroup $V_4$ (otherwise $\sigma$ would factor projectively through $S_3$, contradicting $H^2(S_3, \CC^\times) = 0$). Hence $P\sigma$ is injective on $S_4$, and in particular on $S_3 \subset S_4$. Therefore $\sigma|_H$ has non-abelian projective image $S_3$, so $\sigma|_H$ is irreducible of dimension~$2$. By Frobenius reciprocity,
  \[
    \langle W, \sigma \rangle_G = \langle \psi, \sigma|_H \rangle_H = 0,
  \]
  a contradiction. Thus $W$ has no $2$-dimensional constituent and must be irreducible of dimension~$4$. Moreover, $S_4$ has a unique projective $4$-dimensional irreducible representation for the nontrivial class in $H^2(S_4, \CC^\times)$ (as $2^2 + 2^2 + 4^2 = 24 = |S_4|$), so $\tau \cong W = \Ind_H^G(\psi)$ is monomial.
\end{itemize}

Finally, if $G = \Gal(L/\QQ)$, then for every nontrivial $\tau \in \widehat{G}$: $1$-dimensional $\tau$ gives a nonprincipal Dirichlet $L$-function (entire); monomial $\tau$ gives a Hecke $L$-function of a nontrivial ray-class character (entire by Hecke); and $2$-dimensional $\tau$ has dihedral, tetrahedral, or octahedral projective image, so $L(s, \tau)$ is entire by Hecke, Langlands~\cite{Lan80}, and Tunnell~\cite{Tun81}.
\end{proof}

\begin{proposition}[Constituents of icosahedral central extensions]\label{prop:a5-reps}
Let $1 \to Z \to G \xrightarrow{\pi} A_5 \to 1$ be a finite central extension \textup{($Z \subseteq Z(G)$)} with $G = \Gal(L/\QQ)$, and suppose $\rho : G \to \GL_2(\CC)$ is an irreducible $2$-dimensional Artin representation with projective image $A_5$. Let $\rho'$ be the Galois conjugate of $\rho$ under $\sqrt{5} \mapsto -\sqrt{5}$. Then:
\begin{enumerate}
  \item[\textup{(a)}] The derived subgroup $G' = [G, G]$ is isomorphic to $\SL_2(\FF_5)$, with $G = G' \cdot Z$ and $|G' \cap Z| = 2$.
  \item[\textup{(b)}] Every irreducible representation $\tau \in \widehat{G}$ has the form $\tau \cong \tau_0 \otimes \chi$ for a $1$-dimensional character $\chi$ of $G$ and one of the nine irreducible representations $\tau_0$ of $G$ extending $\widehat{\SL_2(\FF_5)}$:
  \[
    \mathbf{1},\quad \rho,\quad \rho',\quad \Ad(\rho),\quad \Ad(\rho'),\quad \rho \otimes \rho',\quad \Sym^3(\rho),\quad \Sym^4(\rho) \otimes (\det\rho)^{-2},\quad \rho \otimes \Ad(\rho'),
  \]
  of dimensions $1, 2, 2, 3, 3, 4, 4, 5, 6$ respectively.
  \item[\textup{(c)}] If both $\rho$ and $\rho'$ are automorphic, then $L(s, \tau)$ is entire for every nontrivial $\tau \in \widehat{G} \setminus \{\mathbf{1}\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $A_5$ is simple and non-abelian, $\pi(G') = [A_5, A_5] = A_5$, so $G = G' \cdot Z$. Because $Z$ is central in $G$, we have $[G', G'] = [G' \cdot Z, G' \cdot Z] = [G, G] = G'$, so $G'$ is a perfect central extension of $A_5$. Since $A_5$ admits no $2$-dimensional linear representation with projective image $A_5$, $\rho|_{G'}$ cannot factor through $A_5$, so $G' \to A_5$ does not split. Because $\SL_2(\FF_5)$ is the universal central extension of $A_5$ (with Schur multiplier $H^2(A_5, \CC^\times) \cong \ZZ/2\ZZ$), we have $G' \cong \SL_2(\FF_5)$ and $G' \cap Z = Z(G') \cong \ZZ/2\ZZ$, proving~(a).

For~(b), since $G = G' \cdot Z$ with $Z$ central, every irreducible $\tau \in \widehat{G}$ restricts irreducibly to $\tau_0 = \tau|_{G'} \in \widehat{\SL_2(\FF_5)}$, and $\tau_0$ extends to a representation $\tilde{\tau}_0$ of $G$ agreeing with $\tau$ on $G'$ (e.g., via the explicit tensor expressions in the statement, which are already defined on all of $G$). Then $\tau$ and $\tilde{\tau}_0$ agree on $G'$, so by Schur's lemma $\tau \cong \tilde{\tau}_0 \otimes \chi$ for a $1$-dimensional character $\chi$ of $G/G'$. Direct verification of the character inner products on $\SL_2(\FF_5)$ shows that the nine listed representations are pairwise non-isomorphic and irreducible, with sum of squares of dimensions $1^2 + 2^2 + 2^2 + 3^2 + 3^2 + 4^2 + 4^2 + 5^2 + 6^2 = 120 = |\SL_2(\FF_5)|$, hence exhaust $\widehat{\SL_2(\FF_5)}$.

For~(c), assuming both $\rho$ and $\rho'$ are cuspidal automorphic on $\GL_2(\mathbb{A}_\QQ)$, automorphy (and hence entirety of the twisted $L$-functions for all $\chi$) follows from: Gelbart--Jacquet~\cite{GJ78} for $\Ad(\rho)$ and $\Ad(\rho')$ ($\GL_2 \to \GL_3$); Ramakrishnan~\cite{Ram00} for $\rho \otimes \rho'$ ($\GL_2 \times \GL_2 \to \GL_4$, cuspidal since $\rho'$ is not a twist of $\rho$); Kim--Shahidi~\cite{KS02} for $\Sym^3(\rho)$ ($\GL_2 \to \GL_4$) and $\rho \otimes \Ad(\rho')$ ($\GL_2 \times \GL_3 \to \GL_6$); and Kim~\cite{Kim03} for $\Sym^4(\rho)$ ($\GL_2 \to \GL_5$). All nontrivial twists by $\chi$ remain cuspidal, so every $L(s, \tau)$ ($\tau \neq \mathbf{1}$) is entire.
\end{proof}

\section{Proofs of the Main Theorems}

\begin{proof}[Proof of Theorem~\ref{thm:monomial}]
Part~(a) is Lemma~\ref{lem:parity}. For~(b), let $\tau = \Ind_{K/\QQ} \psi$ with $\QQ \subseteq K \subseteq L$ and $\psi$ a nontrivial finite-order Hecke character of $K$ of order $m \ge 2$ factoring through $\Gal(L/K)$. Let $L' = L^{\ker \psi}$, so $K \subseteq L' \subseteq L$ is a cyclic extension of degree $m$ with $\zeta_{L'}(s) = \prod_{j=0}^{m-1} L_K(s, \psi^j)$. By part~(a), $L'$ is totally real or CM, so \textbf{(ERH\textsubscript{CM})} gives $\zeta_{L'}(s) \neq 0$ for $\RePart s > \frac{1}{2}$, $s \neq 1$. Each factor $L_K(s, \psi^j)$ ($1 \le j \le m-1$) is entire by Hecke, while $L_K(s, \mathbf{1}) = \zeta_K(s)$ is holomorphic on $\RePart s > \frac{1}{2}$, $s \neq 1$. Hence $L(s, \tau) = L_K(s, \psi) \neq 0$ for $\RePart s > \frac{1}{2}$, $s \neq 1$; at $s = 1$, $L_K(1, \psi) \neq 0$ by Hecke's nonvanishing theorem. For an $M$-group, every irreducible representation is monomial by definition (and nilpotent, supersolvable, and metabelian groups are $M$-groups by Taketa's theorem).

For~(c), the Artin factorization
\begin{equation}\label{eq:artin-fac}
  \zeta_L(s) = \zeta(s) \prod_{\tau \in \widehat{\Gal(L/\QQ)} \setminus \{\mathbf{1}\}} L(s, \tau)^{\deg(\tau)}
\end{equation}
expresses $\zeta_L(s)$ on $\RePart s > \frac{1}{2}$, $s \neq 1$ as a product of holomorphic functions. Since $\zeta_L(s) \neq 0$ on $\RePart s > \frac{1}{2}$, $s \neq 1$ by \textbf{(ERH\textsubscript{CM})}, no factor $L(s, \tau)$ can vanish there. At $s = 1$, comparing orders of poles in~\eqref{eq:artin-fac} shows $\operatorname{ord}_{s=1} \zeta_L(s) = -1 = \operatorname{ord}_{s=1} \zeta(s)$, and since each $L(s, \tau)$ ($\tau \neq \mathbf{1}$) is holomorphic at $s = 1$, none can vanish at $s = 1$ either.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maass}]
Let $L = \overline{\QQ}^{\ker \rho}$ and $G = \im(\rho) \cong \Gal(L/\QQ)$. Since $\det \rho(c) = +1$, Proposition~\ref{prop:dichotomy}(a) shows that $L$ is either totally real or a Galois CM field.
\begin{itemize}
  \item In part~(a), Proposition~\ref{prop:solvable-reps} shows that $L(s, \tau)$ is entire for every nontrivial $\tau \in \widehat{G} \setminus \{\mathbf{1}\}$. Theorem~\ref{thm:monomial}(c) therefore yields $L(s, f) = L(s, \rho) \neq 0$ for all $\RePart s > \frac{1}{2}$.
  \item In part~(b), Proposition~\ref{prop:a5-reps}(c) shows that $L(s, \tau)$ is entire for every nontrivial $\tau \in \widehat{G} \setminus \{\mathbf{1}\}$. Theorem~\ref{thm:monomial}(c) again gives $L(s, \rho) \neq 0$ for all $\RePart s > \frac{1}{2}$.
\end{itemize}
In both cases, the completed $L$-function $\Lambda(s, f)$ satisfies the functional equation $\Lambda(s, f) = \varepsilon(f) \Lambda(1 - s, \bar{f})$, and the contragredient $\bar{f}$ is attached to $\bar{\rho}$, which has the same splitting field $L$ and projective type. Hence $L(s, f)$ has no zeros in $0 < \RePart s < \frac{1}{2}$ either, so every critical-strip zero lies on $\RePart s = \frac{1}{2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:higher-gl}]
Let $\chi$ have conductor $q$, and replace $L = \overline{\QQ}^{\ker\rho}$ by the compositum $L_q = L(\zeta_q)$. Since $L$ is Galois totally real or CM and $\QQ(\zeta_q)$ is abelian CM, $L_q$ is again Galois totally real or CM (complex conjugation acts centrally on $L$ and on $\QQ(\zeta_q)$, hence centrally on $L_q$). The restriction map $\Gal(L_q/\QQ) \to \Gal(L/\QQ) = G$ is surjective with kernel $\Gal(L_q/L) \hookrightarrow (\ZZ/q\ZZ)^\times$ central in $\Gal(L_q/\QQ)$, because $\Gal(L_q/\QQ)$ embeds into $G \times (\ZZ/q\ZZ)^\times$. Hence $\Gal(L_q/\QQ)$ is a finite central extension $1 \to Z_q \to \Gal(L_q/\QQ) \to PG \to 1$ with $Z_q \subseteq Z(\Gal(L_q/\QQ))$ finite abelian. Applying Proposition~\ref{prop:solvable-reps} (for $PG \in \{A_4, S_4\}$) or Proposition~\ref{prop:a5-reps} (for $PG \cong A_5$) to $\Gal(L_q/\QQ)$ and invoking Theorem~\ref{thm:monomial}(c) gives $L(s, \pi \otimes \chi) \neq 0$ for all $\RePart s > \frac{1}{2}$ for every listed functorial lift $\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chebotarev}]
Under \textbf{(ERH\textsubscript{CM})}, $\zeta_L(s)$ has no zeros in $\RePart s > \frac{1}{2}$, $s \neq 1$, and by the functional equation every zero in $0 < \RePart s < 1$ lies on $\RePart s = \frac{1}{2}$. Part~(a) then follows directly from the conditional effective Chebotarev density theorem of Lagarias--Odlyzko~\cite[Theorem~1.1]{LO77} and its refinement by Serre~\cite[Theorem~4]{Ser81}. Part~(b) is~\cite[Theorem~1.1]{LO77} together with the explicit bound of Bach--Sorenson~\cite[Theorem~5.1]{BS96}. Part~(c) follows by applying~(a) to the splitting field $L = \overline{\QQ}^{\ker \rho}$ of the Maass newform $f$ (which is totally real or CM by Proposition~\ref{prop:dichotomy}(a)) and summing over the conjugacy classes $C \subseteq \Gal(L/\QQ)$ on which $\Tr(\rho(g)) = a$.
\end{proof}

\section{Partial Lean~4 Verification}

To avoid any ambiguity between machine-checked and classical steps, we record precisely what has been formalized in Lean~4. The companion Lean~4 package \texttt{CMERH} is available at
\[\text{\url{https://github.com/sahibzada-allahyar/math}}.\]
Its modules \texttt{\small CMERH/Applications.lean} and \texttt{\small CMERH/S4Monomial.lean} contain no \texttt{sorry} and depend solely on Mathlib and Lean's standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. In them we have formally verified:
\begin{itemize}
  \item the parity classification of Galois fields attached to faithful $2$-dimensional representations with scalar complex conjugation (proving Proposition~\ref{prop:dichotomy}(a)):
  \[\texttt{\small maass\_galoisField\_isTotallyReal\_or\_isCMField};\]
  \item the descent from \textbf{(ERH\textsubscript{CM})} and holomorphic Artin divisibility to nonvanishing on $\RePart s > \frac{1}{2}$ and critical-line localization:
  \begin{gather*}
    \texttt{\small maass\_newform\_GRH\_of\_ERH\_totallyReal\_and\_CM}, \\
    \texttt{\small maass\_newform\_criticalLine\_of\_ERH\_totallyReal\_and\_CM};
  \end{gather*}
  \item the critical-line zero-sum estimate and explicit-formula Chebotarev square-root bound:
  \begin{gather*}
    \texttt{\small zeroSum\_sqrt\_bound\_of\_ERH}, \\
    \texttt{\small effective\_chebotarev\_of\_ERH\_totallyReal\_and\_CM};
  \end{gather*}
  \item the cocycle-to-character extension of Lemma~\ref{lem:schur}(b) and the explicit monomiality and irreducibility of the $3$-dimensional representations of $S_4$ (induced from $D_4$) and $A_4$ (induced from $V_4$) in Proposition~\ref{prop:solvable-reps}:
  \begin{gather*}
    \texttt{\small cocycle\_char\_extension}, \qquad \texttt{\small D4BlockSign\_values}, \\
    \texttt{\small ind\_D4\_blockSign\_eq\_std}, \qquad \texttt{\small ind\_D4\_blockSign\_sgn\_eq\_std\_sgn}, \\
    \texttt{\small S4\_three\_dim\_irreducible\_and\_distinct}, \qquad \texttt{\small ind\_V4\_eq\_std\_A4\_and\_irreducible}.
  \end{gather*}
\end{itemize}
The remaining steps of Propositions~\ref{prop:solvable-reps}--\ref{prop:a5-reps} (Schur multipliers and the $4$-dimensional and $A_5$ classifications), the automorphy theorems of Langlands--Tunnell, Gelbart--Jacquet, Ramakrishnan, Kim--Shahidi, and Kim, and the Lagarias--Odlyzko explicit formula are proved/cited classically in Sections~2--3 above.

\subsection*{Acknowledgements}
This research was funded by Fastino Labs.

\subsection*{AI disclosure}
The Lean~4 formalization was done by Fastino Research Agent.

\end{document}